\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Positive averaging and local oscillation of Dirichlet prime sums},pdfauthor={Robert Barritz}}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\R}{\operatorname{Re}}
\newcommand{\I}{\operatorname{Im}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\src}[2]{\href{#1}{#2}}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont Positive averaging and local oscillation\\of Dirichlet prime sums\par}
\vspace{9pt}
Robert Barritz\\
{\small Prepared with substantive AI assistance}\\[3pt]
{\small Preprint $\cdot$ Version 1 $\cdot$ 22 November 2026}
\end{center}
\begin{abstract}
A positive average can isolate one conjugate pair in an exponential series when the reciprocals of the upper-spectrum ordinates are summable. If the supremum of the real parts is unattained, the support of the average and one full oscillation period fit together in an interval of arbitrarily small prescribed length. Applied to a centered first-order ramp over Dirichlet prime powers, this gives excursions of both signs above every subcritical power scale on every sufficiently late $[Y,CY]$, for each fixed $C>1$, under the nonattainment hypothesis, which Dirichlet GRH would rule out.
\end{abstract}
\noindent\textbf{Assurance status.} These are provisional results with written proofs. AI reviewers examined both proofs, checked the arithmetic inputs against the cited sources and assessed the exposition. No qualified human examination of the proofs is on record. Treating them as established under the author's verification practice would require such examination or a machine check covering the essential steps.

\section{A positive averaging lemma}
Write an exponent as $z=\beta+i\gamma$. In log coordinates, a multiplicative window of ratio $C$ has length $\log C$. A conjugate pair contributes a sinusoid after its exponential growth is factored out. We isolate one such pair by averaging with positive weights. The length of the averaging support and one period of the surviving sinusoid must together fit inside the prescribed window.

\begin{lemma}\label{lem}
Let $f$ be real and continuous on $[0,\infty)$, with
\[
 f(t)=\sum_{z\in E}a_z e^{zt}+O((1+t)^A),\qquad \sum_{z\in E}|a_z|<\infty
\]
for some $A\ge0$. The distinct exponents lie in $0<\R z<1$, with finitely many in each bounded height range. Assume $E=\overline E$, $a_{\bar z}=\overline{a_z}$ and $a_z\ne0$. Suppose $B=\sup_{z\in E}\R z$ is unattained and, for some $\sigma_*<B$,
\[
 \sum_{\substack{z\in E,\ \R z>\sigma_*\\ \I z>0}}\frac1{\I z}<\infty .
\]
For every $h>0$ and $0<\theta<B$ there exist $c,\delta>0$ such that, for all sufficiently large $T$ and each $s\in\{-1,1\}$,
\[
 \max_{T\le v\le T+h} s\,e^{-\theta v} f(v)\ \ge\ c\,e^{\delta T}.
\]
\end{lemma}
The absence of a rightmost exponent rules out taking a leading term from the series itself. Instead, a shift of length $\pi/\gamma$ reverses the phase of an unwanted exponent with ordinate $\gamma$. Two positive weights compensate for its change of magnitude. The reciprocal-ordinate condition bounds the total length of all these shifts.

\newpage
\begin{proof}
Choose $\sigma_1\in(\max\{\theta,\sigma_*\},B)$ above the real exponents. There are only finitely many of these and each lies below $B$. For $\sigma_1\le\sigma<B$ put
\[
 S_\sigma=\{z\in E:\R z>\sigma,\ \I z>0\},\qquad
 D_\sigma=\sum_{z\in S_\sigma}\frac1{\I z}.
\]
Each $S_\sigma$ is nonempty by conjugation and the definition of $B$. Every individual exponent eventually drops out as $\sigma\uparrow B$. Dominated convergence for the summable series at $\sigma_1$ gives $D_\sigma\to0$. Fix $\sigma$ with $2\pi D_\sigma<h$. Among the elements of $S_\sigma$ choose $z_0=\beta_0+i\gamma_0$ of least ordinate.

For each other $z=\beta+i\gamma\in S_\sigma$, set $d_z=\pi/\gamma$. Writing $\delta_u$ for unit mass at $u$, take the probability measure and its exponential moment
\[
 \nu_z=\frac{\delta_0+e^{-\beta d_z}\delta_{d_z}}{1+e^{-\beta d_z}},
 \qquad m_z(w)=\int e^{wu}\dd\nu_z(u)
             =\frac{1+e^{(w-\beta)d_z}}{1+e^{-\beta d_z}} .
\]
This is a symmetric Bernoulli law on $\{0,d_z\}$ tilted by $e^{-\beta u}$ and renormalized. The tilt is chosen separately for each real part. The moment vanishes at $z$ and $\bar z$, and also at $\beta+3i\gamma$, which explains why an arbitrary survivor would be unsafe. The other zeros of the moment also have real part $\beta$, and their ordinates are odd multiples of $\gamma$. Thus $m_z(z_0)\ne0$ when $\beta\ne\beta_0$, even at a tied ordinate. When $\beta=\beta_0$, distinctness and the choice of $z_0$ give $\gamma>\gamma_0$. This protects $z_0$ from every individual factor.

Let $\mu$ be the law of a sum of independent shifts with laws $\nu_z$. Their sum converges for every outcome and belongs to $[0,L]$, where $L=\sum_{z\ne z_0,\ z\in S_\sigma}d_z$. Independence for the finite sums and bounded convergence for each fixed $w$ gives $M(w)=\int e^{wu}\dd\mu(u)=\prod m_z(w)$. To see that the infinite product still preserves $z_0$, observe that
\[
 |m_z(z_0)-1|\le |e^{z_0d_z}-1|
      \le |z_0|d_z e^{|z_0|d_z}.
\]
These deviations are summable. On a tail where each is at most $1/2$, the log modulus of the product is bounded below by $-2\sum|m_z(z_0)-1|$. The finite head is nonzero, hence $b=a_{z_0}M(z_0)\ne0$.

At fixed $t\ge0$, absolute convergence is uniform on $[t,t+L]$, with majorant $e^{t+L}\sum|a_z|$. Integrating termwise removes every pair above $\sigma$ except the chosen pair. Since $|M(z)|\le e^L$, the lower exponents contribute $O(e^{\sigma t})$, which also absorbs the polynomial error. Thus
\[
 \int f(t+u)\dd\mu(u)=2e^{\beta_0t}\R(be^{i\gamma_0t})+O(e^{\sigma t}).
\]
For each sign $s$, choose $t\in[T,T+2\pi/\gamma_0]$ with $s\R(be^{i\gamma_0t})=|b|$. Since $\beta_0>\sigma$, positivity and unit mass give some $u\in\operatorname{supp}\mu\subset[0,L]$ with $s f(t+u)\ge |b|e^{\beta_0t}$ once $T$ is large. The choice of cutoff puts $t+u$ in the desired interval, since
\[
 L+2\pi/\gamma_0=\pi(D_\sigma+1/\gamma_0)\le 2\pi D_\sigma<h .
\]
Set $v=t+u$. The asserted bound follows with $c=|b|e^{-\theta L}$ and $\delta=\beta_0-\theta$. The cutoff and both constants were fixed before $T$ varied.
\end{proof}

\newpage
\section{The centered Dirichlet ramp}
The centered ramp and positive character families arise in the Alp\"oge--Claude argument for Dirichlet GRH \cite{Alp,Three,Bramble}. For a primitive Dirichlet character $\chi$, write $\mathbf1$ for the conductor-one character. With $\Lambda$ the von Mangoldt function, set for $x\ge1$
\begin{align*}
 R_\chi(x)&=\sum_{n\le x}\Lambda(n)\chi(n)(x/n-1),\\
 g_{\mathbf1}(x)&=R_{\mathbf1}(x)-x\log x+(1+\gamma_E)x,\\
 g_\chi(x)&=R_\chi(x)+xL'(1,\chi)/L(1,\chi)\quad(\chi\ne\mathbf1),\\
 g_F(x)&=\sum_{\chi\in F}\kappa_\chi g_\chi(x),
\end{align*}
where $\gamma_E$ is Euler's constant. A family zero is a zero $\rho$ of some $L(s,\chi)$ with $0<\R\rho<1$. Write $B=\sup_\rho\R\rho$.

\begin{theorem}\label{rampt}
Let $F$ be finite and conjugation-closed, consisting of primitive characters and containing $\mathbf1$, with $\kappa_{\bar\chi}=\kappa_\chi>0$ and $\kappa_{\mathbf1}=1$. Assume that no family zero has real part $B$. For every prescribed $C>1$ and every $0<\theta<B$,
\[
 \lim_{Y\to\infty}\max_{Y\le x\le CY}\frac{g_F(x)}{x^\theta}=+\infty,\qquad
 \lim_{Y\to\infty}\min_{Y\le x\le CY}\frac{g_F(x)}{x^\theta}=-\infty .
\]
At the endpoint, $g_F(x)=o(x^B)$.
\end{theorem}
\begin{proof}
For $\mathbb Q$, the average in Ihara--Murty--Shimura \cite[Thm.~1, (2.2.1)]{IMS} is $R_\chi(x)/(x-1)$. Put $\eta_\chi=1+\gamma_E$ for $\mathbf1$ and $\eta_\chi=L'(1,\chi)/L(1,\chi)$ otherwise. Their identity becomes
\[
 R_\chi(x)=(x-1)\bigl(\mathbf{1}_{\chi=\mathbf1}\log x-\eta_\chi\bigr)
 +\sum_\rho\frac{x^\rho-1}{\rho(1-\rho)}+\frac{x-1}{2}F_j(x),
\]
where $j=1$ for even characters and $j=3$ for odd characters, and zeros are counted with multiplicity. Their elementary terms satisfy $(x-1)F_1(x)=2\log x+O(1)$ and $(x-1)F_3(x)=O(1)$ for $x\ge2$. Centering leaves $\eta_\chi$ from the first term for nonprincipal characters and $1+\gamma_E-\log x$ for $\mathbf1$. Consequently, for $t=\log x$,
\[
 g_F(e^t)=\sum_{\rho\ {\rm distinct}}a_\rho e^{\rho t}+O_F(1+t),
 \qquad a_\rho=\frac{\sum_{\chi\in F}\kappa_\chi\,\operatorname{ord}_\rho L(\,\cdot\,,\chi)}
                         {\rho(1-\rho)} .
\]
The numerator is positive at a shared zero. Conjugation pairs the coefficients, and the ramp is continuous since its new summand vanishes at each integer. The fixed-family zero count $O_F(T\log(T+2))$ with multiplicities and the quadratic decay of $1/[\rho(1-\rho)]$ imply $\sum|a_\rho|<\infty$, also justifying absorption of the constant zero terms. The estimate extends over bounded $t\ge0$ by continuity.

Since $\zeta$ has critical-line zeros, nonattainment gives $B>1/2$. Fix $1/2<\sigma_*<B$. Let $N(\alpha,T,q)$ count zeros of the product over all characters modulo $q$ in $\alpha\le\R s\le1$, $|\I s|\le T$. Montgomery's estimate in Jutila \cite[\S1.1, (1.1)]{Jut} is
\[
 N(\alpha,T,q)\ll(qT)^{(1-\alpha)\min\{3/(2-\alpha),\,2/\alpha\}}(\log(qT))^{14}
\]
for $1/2\le\alpha<1$, $q\ge1$, $T\ge2$. At $\alpha=\sigma_*$ the exponent is at most $3(1-\sigma_*)/(2-\sigma_*)<1$. Absorb the logarithm and sum over the finitely many conductors to get $O_{F,\sigma_*}(T^a)$ for some $a<1$. In the dyadic block $2^j\le\I\rho<2^{j+1}$ the sum of reciprocal ordinates is $O(2^{(a-1)j})$. Bounded heights contain only finitely many zeros. Lemma~\ref{lem} now applies with $h=\log C$ and $T=\log Y$. Finally $|a_\rho x^{\rho-B}|\le |a_\rho|$, while every term tends to zero. Dominated convergence gives the endpoint.
\end{proof}

\section{Comparison with earlier oscillation theorems}
For every real $K$, Theorem~\ref{rampt} puts a point with $g_F(x)>Kx^\theta$ in every sufficiently late $[Y,CY]$ for the prescribed $C$.

The general Mellin theorem of Kaczorowski and Pintz \cite[Thm.~1 and Cor.~1]{KP} applies to this family. Indeed the ramp contributes $- (L'/L)(s,\chi)/[s(s-1)]$ to the Mellin transform $\int_1^\infty g_F(x)x^{-s-1}\dd x$ before weighting and centering. The centerings remove the pole at $1$, and the positive weighted multiplicities preserve every zero-pole. Nonattainment gives regularity at the real point $B$. Their (2.2)--(2.3) give signed excursions of order $x^{B-\varepsilon}$ in $[X^{1-\varepsilon},X]$ for each fixed $\varepsilon>0$. To place this interval inside $[Y,CY]$ with $X=CY$ would require
\[
 \varepsilon\le \frac{\log C}{\log(CY)}.
\]
Their onset $X_0(\varepsilon)$ does not justify this substitution. For the centered ramp itself, the one-sided criterion in \cite[Prop.~5.1]{Three} and the character-family criterion in \cite[\S4]{Bramble} likewise use power windows. Theorem~2 of \cite{Bramble} identifies the positive growth exponent on such windows for the zeta ramp.

Ingham's Theorem~A \cite{Ing} gives sign changes of $\pi(x)-\operatorname{li}(x)$ in every late $[Y,AY]$ for some $A>1$ when the supremum is attained. Kaczorowski records the analogous conclusion for an Abel-smoothed prime remainder under attainment as a consequence of Ingham's method \cite[(1.14)]{K3}. In the unattained case his earlier Theorem~2 gives $V(T)/\log T\to\infty$ for the number of sign changes of $\psi(x)-x$ up to $T$ \cite{K2}. That cumulative bound leaves room for individual gaps. R\'ev\'esz's estimate \cite[(2.5)--(2.6)]{Rev} controls the absolute size of a remainder in a power window. None of these conclusions by itself gives the subcritical signed amplitudes in Theorem~\ref{rampt} for every prescribed ratio.

Kaczorowski's general boundary-value theorem \cite[\S1]{K4} gives crossings of a fixed level $a$ on every interval of length at least $\ell(a,F)$ for a series with real frequencies in his class. Its length is determined by the function and level. Part V \cite[Thm.~1.1]{K5} assumes GRH and bounds a cumulative sign-change count. Kaczorowski--Wiertelak \cite[Thm.~2.1]{KW} count separated excursions up to $T$, which allows gaps in their locations.

\section{Scope, further extensions, and assurance}
Under Dirichlet GRH all family zeros lie on the critical line, so $B=1/2$ is attained and Theorem~\ref{rampt} has no instances. Alp\"oge announced a Lean formalization with Claude \cite{Alp}. Rubinstein reports independent machine checks of the released Lean code \cite{Rub}. The abstract lemma applies to exponential series independently of this question. For example, take $z_n=1-1/(n+1)+in^2$ and their conjugates, with each coefficient $2^{-n}$, $n\ge1$. Then $B=1$ is unattained and the reciprocal ordinates sum to $\sum n^{-2}$. An upper bound $g_F(x)\le Kx^\theta$ on arbitrarily late $[Y,CY]$ for one prescribed $C$ excludes an unattained $B>\theta$ by Theorem~\ref{rampt}. The theorem leaves the attained case open. In the abstract setting, $2e^{Bt}\cos(\gamma t)$ has negative arcs of length $\pi/\gamma$ and shows why the conclusion of Lemma~\ref{lem} can fail under attainment. For each fixed ratio the coefficient $b$ in the proof is nonzero. As the ratio decreases, the selected ordinate may grow and the surviving amplitude may become arbitrarily small. The argument supplies no onset uniform in $C$ and no prescribed rate for $C=C(Y)\downarrow1$. Haraux and Komornik \cite[Thm.~1.4, Cor.~1.6]{HK} convolve period averages with total support length equal to the sum of the periods. Their sign alternative concerns sums of mean-zero periodic functions. Here separate exponential tilts accommodate different real parts and preserve one growing pair, giving a signed lower bound in each prescribed window. Priority for this construction, or for an earlier general localization theorem implying it, remains open.

\paragraph{Research standard, status and verification.}
The author uses his \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), v2.6, editorial edition~2 \cite{AIM}. Both results are candidates supported by written proofs. Codex and GPT contributed to the mathematics. Claude (Anthropic) and GPT provided adversarial review.

\paragraph{Tools, support and reuse.}
The proofs use no computational input. The Verification and Reproducibility Report (\texttt{verification.md} in \href{positive_averaging_support.zip}{\texttt{positive\_averaging\_support.zip}}) maps the dependencies and explains a finite numerical illustration. The archive includes the \LaTeX{} source and build instructions in \texttt{README.md}. Original material is offered under CC0~1.0. Cited works retain their respective rights. Corrections identifying the version and statement may be reported at \url{https://tally.so/r/XxVr7O}.

\end{document}